\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}

\newtheorem{lem}{Lemma}[section]

\theoremstyle{definition}
\newtheorem{example}[lem]{Example}
\newtheorem*{question}{Question}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\dest}[2]{\hyperref[#1]{#2}}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{21 December 2026}

\title[Finite tests for reflection positivity]{A strict hierarchy of rational time filters for reflection positivity}
\hypersetup{pdftitle={A strict hierarchy of rational time filters for reflection positivity},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
For each $n\ge2$ we construct a strictly positive rational Fourier multiplier for a scalar Euclidean Gaussian field. Its time kernel decays exponentially. At every spatial momentum the reflected form is positive on every nonzero time filter whose Laplace transform is strictly proper and has at most $n$ poles, counted with multiplicity, in the open left half-plane and no other poles. A real filter with a single pole of multiplicity $n+1$ makes the form negative on an open set of momenta. The proof uses $n$ positive real frequencies as interpolation nodes. The first filter that can cancel all of them can also expose a nonreal conjugate pair.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt
\tableofcontents
\medskip
\begin{center}
\textsc{Principal results}\par\smallskip
\small
\renewcommand{\arraystretch}{1.19}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.327\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.167\linewidth}@{}}
\toprule
\textbf{Hypotheses} & \textbf{Conclusion} & \textbf{Result / proof}\\
\midrule
Any $n\ge2$ and any spatial dimension & The order-$n$ test holds at all momenta and the order-$(n+1)$ test fails & \dest{main}{Theorem A}, \dest{low}{proof}\\
Left half-plane poles of total order at most $n$ & Interpolation bound uniform in the spatial momentum & \dest{int}{Lemma \ref*{int}}\\
A real filter of order $n+1$ & Strict negativity near zero momentum and failure on smooth tests & \dest{high}{Section \ref*{high}}\\
Three real masses and one conjugate pair & An explicit negative rational value for an order-four filter & \dest{four}{Example \ref*{four}}\\
\bottomrule
\end{tabularx}
\end{center}
\section{What a test of order \texorpdfstring{$n$}{n} can detect}
A positive spectral density defines a covariance. Reflection positivity asks a further question about the correlations across a time slice. For a single real frequency $a>0$ the calculation at zero spatial momentum is
\[
 \int_0^\infty\!\!\int_0^\infty
 \overline{f(t)}\frac{e^{-a(t+u)}}{2a}f(u)\,\dd t\,\dd u
 =\frac1{2a}\left|\int_0^\infty e^{-at}f(t)\,\dd t\right|^2 .
\]
A conjugate pair of nonreal frequencies contributes a real expression of either sign. How many degrees of freedom must the test function have before it can reveal that sign?

\Needspace{5\baselineskip}
Arici, Becker, Ripken, Saueressig and van Suijlekom \cite[Theorem~3.7]{Arici} characterize full reflection positivity for real rational propagators without poles on the nonnegative axis. All poles must lie on the negative real axis, be simple and have nonnegative residues. We quantify how long a violation of that condition can remain invisible to a restricted class of time profiles.

\section{The reflected form and the construction}\label{form}
Take a translation-invariant scalar Gaussian field with Euclidean Fourier covariance $C(p_0^2+|\mathbf p|^2)$. At fixed spatial momentum $p=|\mathbf p|$, a pole term $1/(s+a^2)$, $\Re a>0$, contributes $\exp(-w_a |t|)/(2w_a)$ to the time kernel, where $w_a=\sqrt{p^2+a^2}$ has positive real part. Thus for a test $f$ supported on positive time, with Laplace transform $r$, its contribution to the reflected quadratic form is
\[
 \frac{r(w_a)r^\#(w_a)}{2w_a},\qquad r^\#(z)=\overline{r(\bar z)}.
\]
This follows by integrating the kernel at $t+u$ against $\overline{f(t)}f(u)$. The expression is a modulus square divided by $2w_a$ only when $w_a$ is real.

Call a time filter of order at most $n$ one whose Laplace transform is a strictly proper rational function of denominator degree at most $n$ with poles in the open left half-plane. Equivalently it is a sum of polynomially weighted decaying exponentials with total pole multiplicity at most $n$ after cancellation. This counts the order of the whole filter, including a linear combination. It does not bound the number of time samples or the dimension of an arbitrary test space.

We take the scalar Fourier transform in time with inverse measure $\dd p_0/(2\pi)$. A covariance $C$ passes the test of order $n$ when the sum $Q_p(r)$ of its reflected pole contributions, including residues, is nonnegative for all filters of order at most $n$ at every $p\ge0$.

\begin{thm}\label{main}
For $n\ge2$ put
\[
 a_j=1+\frac{j}{n+1}\quad(1\le j\le n),\qquad
 b=2+\tfrac32 i,\qquad \epsilon=2^{-22n-3},
\]
\[
 C_n(s)=\sum_{j=1}^n\frac1{s+a_j^2}
 +\epsilon\left(\frac1{s+b^2}+\frac1{s+\bar b^2}\right).
\]
Then $C_n(s)>0$ on $[0,\infty)$ and the time kernel at each momentum is bounded in absolute value by $(n+2\epsilon)e^{-|t|}/2$. Writing $P=\sqrt{1+p^2}$ and $v_j=\sqrt{p^2+a_j^2}$, every filter of order at most $n$ satisfies
\begin{equation}\label{bound}
 Q_p(r)\ \ge\ \frac1{8P}\max_{1\le j\le n}|r(v_j)|^2 .
\end{equation}
The bound is strictly positive for nonzero $r$. Some real filter of order $n+1$ has $Q_p(r)<0$ for all sufficiently small $p\ge0$. The corresponding scalar covariance fails reflection positivity in every spatial dimension.
\end{thm}

Indeed $\Re b^2=7/4>0$, so the sum of the two conjugate terms is positive on the stated axis. The Fourier multiplier is bounded and defines a positive tempered covariance. If $w=\sqrt{p^2+b^2}$, then $\Re w\ge P$ by $(\Re w)^2=(|p^2+b^2|+p^2+\Re b^2)/2$. Also $v_j\ge P$. Summing the time kernels gives the asserted exponential bound.

\section{Interpolation uniform in momentum}\label{low}
As $p$ increases the real frequencies approach each other. Uniformity is possible because the distance of the complex frequency to each interpolation node decreases at the same rate.
\begin{lem}\label{int}
For every $p\ge0$ and every rational filter of order at most $n$,
\[
 \max\{|r(w)|,|r(\bar w)|\}\le 2048^n\max_j|r(v_j)|.
\]
\end{lem}
\begin{proof}
We have $P\le v_j\le2P$, $\Re w\ge P$ and $|w|\le(5/2)P$. Subtracting squares gives
\[
 |w-v_j|=\frac{|b^2-a_j^2|}{|w+v_j|}\le\frac{6}{P},\qquad
 |v_j-v_k|=\frac{|a_j-a_k|(a_j+a_k)}{v_j+v_k}
 \ge\frac{|j-k|}{2(n+1)P}.
\]
For a left half-plane pole $\alpha$, $|w-\alpha|\ge P$ and
\[
 \left|\frac{v_j-\alpha}{w-\alpha}\right|
 \le 1+\frac{|v_j|+|w|}{P}<6.
\]
Write $r=A/D$ in lowest terms. Since $\deg A<n$ we can interpolate the numerator at all $n$ nodes. With $M=\max_j|r(v_j)|$ this gives
\begin{align*}
 |r(w)|&\le \sum_{j=1}^n |r(v_j)|\left|\frac{D(v_j)}{D(w)}\right|
 \prod_{k\ne j}\frac{|w-v_k|}{|v_j-v_k|}\\
 &\le 6^n M[12(n+1)]^{n-1}
 \sum_{j=1}^n\frac1{(j-1)!(n-j)!}
 = 6^n M\frac{[24(n+1)]^{n-1}}{(n-1)!}.
\end{align*}
Use $(n-1)!\ge((n-1)/e)^{n-1}$ and $(n+1)/(n-1)\le3$ to obtain the claim. The same estimates apply at $\bar w$.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{main}]
The form is
\[
 Q_p(r)=\sum_{j=1}^n\frac{|r(v_j)|^2}{2v_j}
 +\epsilon\Re\!\left(\frac{r(w)\overline{r(\bar w)}}{w}\right).
\]
The sum is at least $M^2/(4P)$. The absolute value of the last term is at most $\epsilon\,2048^{2n}M^2/P=M^2/(8P)$. This proves \eqref{bound}. If $M=0$, the numerator has $n$ distinct zeros and degree below $n$, hence vanishes identically. The estimate survives integration in spatial momentum, even for measurable families of admissible profiles with integrable form.
\end{proof}

\section{Cancellation at the next order}\label{high}
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
At $p=0$ take the real filter
\[
 r_A(z)=\frac{\prod_j(z-a_j)}{(z+A)^{n+1}},\qquad A>0 .
\]
All real-frequency contributions vanish. The remaining value is
$\epsilon\Re(r_A(b)^2/b)$. Varying $A$ leaves every cancellation intact. A continuous choice of argument of $r_A(b)^2/b$ changes by $2(n+1)\arg b$ from $A=0$ to infinity. Since $\arg b=\arctan(3/4)>\pi/6$, the swept interval has length greater than $\pi$ for every $n\ge2$. Somewhere its cosine is strictly negative.

By continuity the same filter works on a ball about zero spatial momentum. In positive spatial dimension multiply the inverse Laplace transform by the inverse Fourier transform of a nonzero smooth spatial bump supported in that ball. In spatial dimension zero use the time profile alone. The result has a strictly negative form. Approximation of the time profile in $L^1(0,\infty)$ by smooth compactly supported functions preserves strict negativity, since the time kernels are uniformly bounded. One may also truncate the spatial Schwartz function smoothly, by Plancherel and the same kernel bound. This gives a smooth test supported strictly on the positive-time side.
\end{proof}

\begin{example}\label{four}
For $n=3$ and $A=1$, the masses are $5/4,3/2,7/4$. Partial fractions give
\[
 r_1(z)=\frac1{z+1}-\frac{15}{2(z+1)^2}
       +\frac{299}{16(z+1)^3}-\frac{495}{32(z+1)^4}.
\]
The profile $e^{-t}(1-15t/2+299t^2/32-165t^3/64)$ has this transform. Substitution at $b=2+3i/2$ gives
\[
 Q_0(r_1)=-2^{-69}\,\frac{1541}{3796875}.
\]
The multiplicity of the single filter pole is four. Cancellation of the three positive terms is exact, so the sign can be checked using rational arithmetic alone.
\end{example}

\section{Continuous mass distributions}
The result concerns a scalar two-point function. Exponential decay and every test up to a prescribed finite order can coexist with a negative reflected form. In particular these tests alone cannot certify full reflection positivity. The construction makes no assertion about interacting gauge fields.

\begin{question}
Replace the discrete real part of $C_n$ by $\int_1^2(s+a^2)^{-1}\dd a$ and keep the same pair $b,\bar b$ with weight $\epsilon$. What is the sharp asymptotic growth, as $\epsilon\downarrow0$, of the least rational filter order detecting negativity at some spatial momentum?
\end{question}
For discrete masses the first failure comes from vanishing at every real node. In the continuous problem a nonzero rational numerator cannot vanish on a whole interval. The corresponding issue is how small the integrated positive contribution can be made while retaining the phase and size needed at the nonreal frequency.
\bibliographystyle{plain}
\bibliography{Reflection-positivity}

\begin{thebibliography}{1}

\bibitem{Arici}
Francesca Arici, Daniel Becker, Chris Ripken, Frank Saueressig, and Walter~D.
  van Suijlekom.
\newblock Reflection positivity in higher derivative scalar theories, 2017.
\newblock \href{https://arxiv.org/abs/1712.04308}{arXiv:1712.04308}, Theorem
  3.7.

\end{thebibliography}
\end{document}